\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage{fancyhdr}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,microtype,enumitem}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{263E3A}
\definecolor{wine}{HTML}{713444}
\usepackage[colorlinks=true,linkcolor=wine,citecolor=ink,urlcolor=ink,pdftitle={The Triangle of Silence},pdfauthor={Nathan Strech}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\half}{\tfrac12}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\T}{\mathcal{T}}
\newcommand{\Quad}{\mathcal{Q}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist{itemsep=2pt,topsep=3pt}
\title{\vspace{-1.6cm}\color{ink}\textbf{The Triangle of Silence}\\[4pt]\large Spherical triangles and zero reflection in the Kerr--Newman radial equation}
\author{Nathan Strech\\[2pt]\small ORCID \href{https://orcid.org/0009-0002-9371-1815}{0009-0002-9371-1815}\quad\textperiodcentered\quad \href{https://nstre.ch/map}{nstre.ch/map}}
\date{\small 1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
\noindent
For a scalar wave incident from infinity, when can the reflected amplitude vanish at a real frequency? We consider one propagating partial wave on a subextremal Kerr--Newman background. From the radial equation we extract three real parameters $h,f,d$. Zero reflection requires that all three be positive and that the acute angles $\alpha_j=\arccos(\e^{-\pi j})$, $j=h,f,d$, sum to more than $\pi$. Equivalently, they form the angles of a nondegenerate spherical triangle. At fixed $h,f,d$ this test is also sufficient for the \emph{existence} of zeros when the remaining radial parameters $\kappa>0$ and $C\in\mathbb R$ vary freely. We construct a sequence with asymptotically geometric spacing. Physical parameters constrain $\kappa,C$. In a computer-assisted example, changing only the angular index leaves the triangle unchanged while the reflected flux fraction ranges from zero to over $99.99\%$.
\end{abstract}

\paragraph{Research method and review status.}
Nathan Strech directed the inquiry, exchanged results between two AI systems and asked each to challenge and reproduce the other's work. Anthropic's Claude Opus 5.6 proposed the criterion and its spherical interpretation, developed an alternative necessity argument and wrote the initial manuscript, figures and search code. OpenAI's ChatGPT and Codex (GPT-6) developed the rotated-ray and matching proofs, the energy identity and the second bound in Proposition~\ref{prop:energy}, the interval calculation and the comparison of angular modes. Claude gave that proposition its symmetric form and derived Corollary~\ref{cor:finite}. Each system reviewed and edited the other's drafts. The systems shared formulas, numerical seeds and earlier results. Strech reports partial understanding and is reviewing the arguments. Full human verification and external peer review remain outstanding.

\section{Introduction}
A black hole can reflect part of an incident wave through scattering outside its event horizon. Even when little returns, distinguishing a small amplitude from an exact zero requires control of the phase as well as the magnitude. We ask when a single scalar partial wave can have zero reflection, or total transmission, at real frequency. We call such a solution \emph{silent}.

After separation, put the outer horizon at $z=1$ and the second finite singular point at $z=-1$ (Section~\ref{sec:dict}). The radial equation is
\begin{equation}\label{rad}
 (DR')'+\left[\frac{(Lz+S)^2}{D}+\kappa^2D+2\kappa\eta z+C\right]R=0,\qquad D=z^2-1,\quad z>1 .
\end{equation}
Here $\kappa>0$ and $L,S,\eta,C$ are real. They are explicit functions of the black hole and the wave (Section~\ref{sec:dict}). With time dependence $\e^{-\ii\omega t}$, a silent solution is purely ingoing at the horizon and has no outgoing part at infinity (Definition~\ref{def:silent}). Put
\begin{equation}\label{hfd}
 h=L+S,\qquad f=L-\eta,\qquad d=S-\eta ,
\end{equation}
\begin{equation}\label{Delta}
 X_j=\e^{-2\pi j}\quad(j=h,f,d),\qquad \Delta=1-X_h-X_f-X_d-2\sqrt{X_hX_fX_d}\,.
\end{equation}

\begin{theorem}\label{thm:main}
Fix real $L,S,\eta$. The following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Equation \eqref{rad} has a silent solution for some $\kappa>0$ and some real $C$.
\item $\Delta>0$.
\item $h,f,d>0$, and the angles $\alpha_j=\arccos\e^{-\pi j}\in(0,\pi/2)$ satisfy $\alpha_h+\alpha_f+\alpha_d>\pi$.
\item $h,f,d>0$, and there is a nondegenerate convex triangle of great-circle arcs on the unit sphere with angles $\alpha_h,\alpha_f,\alpha_d$.
\end{enumerate}
If they hold, there are silent solutions with $(\kappa_n,C_n)$, $\kappa_n\downarrow0$, and
\[
 \frac{\kappa_{n+1}}{\kappa_n}\to\e^{-\pi/\nu_*},\qquad C_n\to\tfrac14+\nu_*^2-L^2,\qquad
 \sinh^2(\pi\nu_*)=\frac{\Delta}{4\cos\alpha_h\cos\alpha_f\cos\alpha_d},\quad \nu_*>0 .
\]
\end{theorem}

A sum of exactly $\pi$ is excluded. The necessary condition applies pointwise to physical waves. In contrast, a given hole, field and angular mode constrain the radial parameters to a frequency-dependent curve. Section~\ref{sec:num} shows why passing the test cannot decide reflection for one specified wave. Proposition~\ref{prop:energy} adds bounds that do involve $\kappa$ and $C$.

\paragraph{Scope.} We study linear spin-zero test fields with $\omega>\mu\ge0$ on a subextremal hole. The results do not describe the response of a whole beam, electromagnetic or gravitational perturbations, or an extremal horizon. Corollary~\ref{cor:neutral} excludes massless and uncharged scalar fields.

\paragraph{Method.} An integral transform of Whiting type \cite{Whiting} exchanges two exponents. We compare the forward and reverse exchanges on a complex ray using the sharp norm of a rotated Laplace transform. The converse matches two solvable limits at small $\kappa$. A uniform error bound preserves a nonzero winding number, producing exact zeros.

\section{The equation and its three exponents}\label{sec:eq}
\begin{definition}\label{def:silent}
A nonzero solution $R$ of \eqref{rad} on $(1,\infty)$ is \emph{silent} if $(z-1)^{\ii h/2}R$ extends analytically to a neighbourhood of $z=1$, and if for some $A_{\rm in}\ne0$
\[
 R(z)=A_{\rm in}\,\e^{-\ii\kappa z}z^{-1-\ii\eta}\bigl(1+O(1/z)\bigr),\qquad z\to+\infty .
\]
\end{definition}
The construction at infinity in Lemma~\ref{lem:decay} below uses only the differential equation. It gives an incident column and its derivative. The conjugate column is outgoing. Their leading Wronskian, multiplied by $D$, is $2\ii\kappa$, so they form a basis. A nonzero outgoing coefficient would leave a term of constant modulus after division by the incident leading term. Thus the condition at infinity selects precisely one line.

\begin{lemma}[Flux]\label{lem:flux}
For a silent solution let $R_1$ be the value of $(z-1)^{\ii h/2}R$ at $z=1$. Then $h|R_1|^2=\kappa|A_{\rm in}|^2>0$. In particular $h>0$ and $R_1\ne0$.
\end{lemma}
\begin{proof}
The coefficients of \eqref{rad} are real, so $-\im(\bar RDR')$ is constant. At the horizon $DR'+\ii hR\to0$. At infinity the derivative estimate in Lemma~\ref{lem:decay} gives $R'/R=-\ii\kappa+O(1/z)$. Evaluation at the two ends gives the identity.
\end{proof}

\paragraph{A symmetric form.} Write $a=h$, $b=d$, $c=f$ and $E=C+L^2$. Then
\begin{equation}\label{LSeta}
 L=\half(a+c-b),\qquad S=\half(a+b-c),\qquad \eta=\half(a-b-c),
\end{equation}
and \eqref{rad} becomes
\begin{equation}\label{sym}
 (DR')'+\left[\frac{a^2}{2(z-1)}-\frac{(b-c)^2}{2(z+1)}+\kappa^2D+\kappa(a-b-c)z+E\right]R=0 .
\end{equation}
We denote this equation by $[a;b,c]$, with $\kappa$ and $E$ understood. It is visibly symmetric in $b$ and $c$. Exchanging them is the exchange of $L$ and $S$. The outer indicial powers are $\pm\ii a/2$. Under a general permutation we keep $E,\kappa$ fixed and recompute $C=E-L^2$. Silent solutions of $[a;b,c]$ are defined as above, with $h$ replaced by $a$ and $\eta$ by $\half(a-b-c)$.

\section{Necessity}\label{sec:nec}
In this section $[a;b,c]$ has a silent solution $R$, for fixed $\kappa>0$ and real $E$. By Lemma~\ref{lem:flux}, $a>0$. Nothing is assumed about the signs of $b$ and $c$.

\subsection{The stripped solution}
Put $x=z-1$ and $D_x=x(x+2)$, and define
\[
 F_a(x)=\e^{\ii\kappa(1+x)}x^{\ii a/2}(x+2)^{\ii(b-c)/2}R(1+x),\qquad F_a(0)=1,
\]
where the last equation fixes the scale of $R$. With $S=\half(a+b-c)$ the equation for $F_a$ is
\begin{equation}\label{strip}
 \begin{gathered}
 D_xF''+P_aF'+Q_aF=0,\qquad P_a=2x+2-2\ii(Sx+a)-2\ii\kappa D_x,\\
 Q_a=q_0-2\kappa(b+\ii)x,\qquad q_0=E-S^2-\ii S-\kappa(a+b+c+2\ii).
 \end{gathered}
\end{equation}
The number $q_0$ is symmetric in $a$ and $b$. Let $\Quad=\{\re x\ge0,\ \im x\le0\}$, and use principal powers of $x$ and $x+2$ there.

\begin{lemma}\label{lem:decay}
$F_a$ is analytic on $\Quad$, and $F_a(x)=O(1/|x|)$, $F_a'(x)=O(1)$ uniformly as $|x|\to\infty$ in $\Quad$. On the positive axis $F_a(x)=\gamma_a x^{-1+\ii b}(1+O(1/x))$ with $a=\kappa|\gamma_a|^2$.
\end{lemma}
\begin{proof}
The only singular points of \eqref{strip} are $x=0$, where $F_a$ is analytic by definition, and $x=-2$. Hence $F_a$ is analytic on $\Quad$. Put $U=\sqrt D\,R$. Then $U''+V U=0$ with $V=\kappa^2+2\kappa\eta/z+O(z^{-2})$. With $U=\e^{-\ii\kappa z}z^{-\ii\eta}u$ and $g=\e^{-2\ii\kappa z}z^{-2\ii\eta}$ this reads $(gu')'=-gWu$, where $W=O(z^{-2})$. Integrate along the vertical half-line from $z$ down to $z-\ii\infty$:
\[
 u'(z)=\int_z^{z-\ii\infty}\frac{g(\zeta)}{g(z)}W(\zeta)u(\zeta)\dd\zeta,\qquad
 u(z)=1-\int_z^{z-\ii\infty}u'(\zeta)\dd\zeta .
\]
For $z\in\Quad$ we have $|g(z-\ii t)/g(z)|\le\e^{\pi|\eta|-2\kappa t}$ and $\int_0^\infty|z-\ii t|^{-2}\dd t\le\pi/(2|z|)$. So $u'$ is bounded by a constant times $\norm u_\infty|z|^{-2}$, and the map $u\mapsto1-\int u'$ is a contraction on bounded functions continuous up to the edges and analytic in the interior of $\Quad\cap\{|z|\ge r_0\}$ for large $r_0$. Its fixed point satisfies $u=1+O(1/z)$, $u'=O(z^{-2})$ uniformly. It gives a solution that is incident on the positive axis. The two-column argument after Definition~\ref{def:silent} now identifies $R$ with a multiple of this solution. The contraction is needed only for large $z=1+x$ in the fourth quadrant. Undoing the factors gives the exponent $-1-\ii\eta+\half\ii a+\half\ii(b-c)=-1+\ii b$ and the stated bounds. The relation for $\gamma_a$ is Lemma~\ref{lem:flux}.
\end{proof}

\subsection{The transform to a silent partner}
Fix $0<\vartheta<\pi/2$. For $y=0$ and for $y\ne0$ with $-\vartheta\le\arg y\le0$ define
\begin{equation}\label{transf}
 G(y)=\int_0^{\infty\e^{-\ii\vartheta}}K(x,y)F_a(x)\dd x,\qquad
 K(x,y)=\e^{-\ii\kappa(y+2)x}\,x^{-\ii a}(x+2)^{-\ii(b-c)} .
\end{equation}
On the ray, $\e^{-2\ii\kappa x}$ decays exponentially and $\e^{-\ii\kappa yx}$ is bounded, because $-\pi<\arg(xy)<0$ for $y\ne0$. The other factors are bounded. The independent damping from the shift by $2$ dominates any fixed number of $y$ derivatives locally, also near zero and along the boundary rays. Thus $G$ is analytic there.

\begin{lemma}\label{lem:partner}
$G=N_{ab}F_b$, where $F_b$ is the stripped function, normalized by $F_b(0)=1$, of a silent solution of $[b;a,c]$ with the same $\kappa$ and $E$. Moreover $b>0$ and
\begin{equation}\label{Nab}
 |N_{ab}|^2=\frac{2\pi a}{\kappa b\,(\e^{2\pi a}-1)} .
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathcal L_b^{(y)}$ be the operator \eqref{strip} in the variable $y$ with $a$ and $b$ exchanged. Direct substitution gives the two identities
\begin{equation}\label{kernelid}
 \partial_x^2(D_xK)-\partial_x(P_aK)+Q_aK=\mathcal L_b^{(y)}K,\qquad
 \partial_x(D_xK)-P_aK=-\ii\kappa y\,D_xK .
\end{equation}
Integrate by parts twice. The boundary term is $D_xK(F_a'+\ii\kappa yF_a)$. It is $O(|x|)$ at zero since $K$ and the stripped data are bounded there. It vanishes at infinity by exponential decay. Hence $\mathcal L_bG=0$.

For real $y\to+\infty$, write $K F_a=\e^{-\ii\kappa yx}x^{-\ii a}\Phi(x)$ with $\Phi(x)=\e^{-2\ii\kappa x}(x+2)^{-\ii(b-c)}F_a(x)$. On the ray $\Phi(x)=\Phi(0)+O(|x|)$ and $\Phi(0)=2^{-\ii(b-c)}$, so
\begin{equation}\label{watson}
 G(y)=2^{-\ii(b-c)}\,\Gamma(1-\ii a)\,(\ii\kappa y)^{-1+\ii a}+O(y^{-2}),\qquad \arg\ii=\tfrac\pi2 .
\end{equation}
To see the error, the remainder integrates against $\exp(-\kappa y|x|\sin\vartheta)|x|$ near zero. The rest decays exponentially in $y$. The constant term uses the gamma integral with $-\pi/2<\arg(\ii x)<\pi/2$. An outgoing part would be of the same order $1/y$ and oscillate like $\e^{2\ii\kappa y}$, so there is none. Thus $G$ is a nonzero solution of the stripped equation of $[b;a,c]$, analytic at $y=0$ and incident at infinity. An analytic solution vanishing to order $n\ge1$ would require $n(n-\ii b)=0$, impossible for real $b$, including $b=0$. Hence $G(0)\neq0$, and $G$ belongs to a silent solution of $[b;a,c]$. Lemma~\ref{lem:flux} gives $b>0$ and $b|G(0)|^2=\kappa|\gamma|^2$ with
\[
 |\gamma|^2=\kappa^{-2}\e^{-\pi a}|\Gamma(1-\ii a)|^2=\kappa^{-2}\e^{-\pi a}\frac{\pi a}{\sinh\pi a}=\frac{2\pi a}{\kappa^2(\e^{2\pi a}-1)} .
\]
Finally $N_{ab}=G(0)$.
\end{proof}

Exchanging $b$ and $c$ first and then applying Lemma~\ref{lem:partner} gives $c>0$ as well. So a silent solution of one of the equations $[a;b,c]$, $[b;a,c]$, $[c;a,b]$ gives one of each, and $a,b,c>0$. In particular we may relabel so that
\begin{equation}\label{order}
 c=\max(a,b,c).
\end{equation}

\subsection{Comparing both directions}
Put $x=\e^{-\ii\vartheta}u$ and $y=\e^{-\ii\vartheta}v$ with $u,v>0$. Equation \eqref{transf} becomes
\[
 N_{ab}F_b(\e^{-\ii\vartheta}v)=\e^{-\ii\vartheta}\,\T_\vartheta\bigl[w\,F_a(\e^{-\ii\vartheta}\,\cdot\,)\bigr](v),\qquad
 \T_\vartheta\varphi(v)=\int_0^\infty\e^{-\ii\kappa\e^{-2\ii\vartheta}uv}\varphi(u)\dd u,
\]
with $w=\e^{-2\ii\kappa x}x^{-\ii a}(x+2)^{-\ii(b-c)}$. Since $-\vartheta<\arg(x+2)<0$ and $b\le c$,
\begin{equation}\label{weight}
 |w|=\exp\bigl[-2\kappa u\sin\vartheta-a\vartheta+(b-c)\arg(x+2)\bigr]<\e^{-\vartheta(a+b-c)},\qquad u>0 .
\end{equation}
The same bound holds with $a$ and $b$ exchanged, because $a\le c$. This is the reason for \eqref{order}.

\begin{lemma}[Merzon and Sadov {\cite[Theorem~1(b)]{MS}}]\label{lem:norm}
On $L^2(0,\infty)$, with $r=2\vartheta/\pi\in(0,1)$,
\[
 \norm{\T_\vartheta}^2=\frac{2\pi}{\kappa}\,r^r(1-r)^{1-r}.
\]
\end{lemma}
\begin{proof}
Let $\hat\varphi(\xi)=\int_0^\infty\varphi(u)u^{-1/2+\ii\xi}\dd u$, so that $2\pi\norm\varphi^2=\norm{\hat\varphi}^2$. For $\varphi\in C_c^\infty(0,\infty)$ and $\zeta=\kappa\e^{\ii(\pi/2-2\vartheta)}$ one finds
$\widehat{\T_\vartheta\varphi}(\xi)=\Gamma(\half+\ii\xi)\zeta^{-1/2-\ii\xi}\hat\varphi(-\xi)$. The squared modulus of the multiplier is $\pi\e^{(\pi-4\vartheta)\xi}/(\kappa\cosh\pi\xi)=(2\pi/\kappa)\,t^{1-r}/(1+t)$ with $t=\e^{2\pi\xi}$. Its supremum is attained at $t=(1-r)/r$, and density gives the statement on all of $L^2$.
\end{proof}

\begin{proof}[Proof of \textup{(i)}$\Rightarrow$\textup{(iii)} in Theorem~\ref{thm:main}]
Let $n_a,n_b$ be the $L^2(0,\infty)$ norms of $F_a(\e^{-\ii\vartheta}\,\cdot\,)$ and $F_b(\e^{-\ii\vartheta}\,\cdot\,)$. They are finite by Lemma~\ref{lem:decay} and nonzero. The reverse exchange returns the same normalized $F_a$ by uniqueness of the analytic solution at zero. Since \eqref{weight} is strict for $u>0$ and each input has nonzero norm, both multiplication estimates are strict. Hence
\begin{equation}\label{twoway}
 |N_{ab}|\,n_b<\e^{-\vartheta(a+b-c)}\norm{\T_\vartheta}\,n_a,\qquad
 |N_{ba}|\,n_a<\e^{-\vartheta(a+b-c)}\norm{\T_\vartheta}\,n_b .
\end{equation}
Multiply these inequalities, cancel $n_an_b$, and insert \eqref{Nab} and Lemma~\ref{lem:norm}. Since $2\vartheta=\pi r$,
\[
 1<\sqrt{(\e^{2\pi a}-1)(\e^{2\pi b}-1)}\;\,r^r(1-r)^{1-r}\,\e^{-\pi r(a+b-c)}\qquad\text{for every }0<r<1 .
\]
The product of the last three factors is smallest at $r=(1+\e^{-\pi(a+b-c)})^{-1}$, where it equals $(1+\e^{\pi(a+b-c)})^{-1}$. Therefore $\sqrt{(\e^{2\pi a}-1)(\e^{2\pi b}-1)}>1+\e^{\pi(a+b-c)}$. Divide by $\e^{\pi(a+b)}$ and use $\cos\alpha_j=\e^{-\pi j}$:
\begin{equation}\label{sincos}
 \sin\alpha_a\sin\alpha_b>\cos\alpha_a\cos\alpha_b+\cos\alpha_c .
\end{equation}
That is $\cos(\pi-\alpha_a-\alpha_b)>\cos\alpha_c$. Both $\pi-\alpha_a-\alpha_b$ and $\alpha_c$ lie in $(0,\pi)$, where the cosine decreases. Hence $\alpha_a+\alpha_b+\alpha_c>\pi$.
\end{proof}

\begin{proof}[Proof of \textup{(ii)}$\Leftrightarrow$\textup{(iii)}]
For $a,b,c>0$ both sides of \eqref{sincos} are positive. Squaring, with $\sin^2\alpha_j=1-X_j$, gives $(1-X_a)(1-X_b)>X_aX_b+X_c+2\sqrt{X_aX_bX_c}$, which is $\Delta>0$. Each step can be reversed. If $\Delta>0$, then every $X_j<1$, so $h,f,d>0$ automatically.
\end{proof}

\subsection{Bounds that involve \texorpdfstring{$\kappa$ and $E$}{kappa and E}}
The triangle condition contains neither $\kappa$ nor $E$. The following bounds do. They are not used in the proof of Theorem~\ref{thm:main}.
\begin{proposition}\label{prop:energy}
Let $[a;b,c]$ have a silent solution and put $\sigma=a+b+c$. No order of the labels is assumed. Then for every $j\in\{a,b,c\}$
\begin{equation}\label{bounds}
 E-\tfrac14>\kappa(\sigma-2j),\qquad E-\tfrac14>\kappa(4j-\sigma)-4\kappa^2 .
\end{equation}
In particular $E>\frac14+\kappa\max(a,b,c)$.
\end{proposition}
\begin{proof}
Set $Y(s)=R(1-\ii s)$ and $P=s^2+2\ii s$ for $s>0$. Here $x=-\ii s$ is on the edge of $\Quad$. Undoing the factors in Lemma~\ref{lem:decay} shows that $Y,Y'$ decay exponentially up to powers. At the other end,
\[
 Y=s^{-\ii a/2}(A+O(s)),\qquad PY'=aY+O(s),\qquad |A|=\e^{-\pi a/4}|R_1|\ne0 ,
\]
by the analytic horizon condition and Lemma~\ref{lem:flux}. Since $D=-P$, $\partial_z=\ii\partial_s$ and $a-b-c=2a-\sigma$, \eqref{sym} gives
\[
 (PY')'+\left[E+\frac{\ii a^2}{2s}-\frac{(b-c)^2}{2(2-\ii s)}
 -\kappa^2P+\kappa(2a-\sigma)(1-\ii s)\right]Y=0 .
\]
Multiply by $\bar Y$ and integrate by parts on $[\delta,T]$. Take real parts \emph{before} passing to the limits. The boundary term $[\re(PY'\bar Y)]_\delta^T$ tends to $-a|A|^2$. The pole at $s=0$ is imaginary and drops out, and $s^2|Y'|^2$ is bounded at zero. Since $[s|Y|^2]_0^\infty=0$, we have $\int_0^\infty s\re(Y'\bar Y)\dd s=-\half\int_0^\infty|Y|^2\dd s$. Thus
\begin{equation}\label{energy}
 \begin{aligned}
 &\bigl(E-\tfrac14+\kappa(2a-\sigma)\bigr)\int_0^\infty |Y|^2\dd s\\
 &\qquad= a|A|^2+\int_0^\infty\Bigl(\bigl|sY'+\half Y\bigr|^2+
 \Bigl[\kappa^2s^2+\frac{(b-c)^2}{4+s^2}\Bigr]|Y|^2\Bigr)\dd s .
 \end{aligned}
\end{equation}
The right side is positive because $a>0$. This is the first bound for $j=a$. Next, for $g=b-c$ and for $g=c-b$,
\[
 \kappa^2s^2+\frac{g^2}{4+s^2}
 =2\kappa g-4\kappa^2+\frac{[\kappa(4+s^2)-g]^2}{4+s^2}\ge2\kappa g-4\kappa^2 .
\]
With $g=b-c$, \eqref{energy} gives $E-\frac14>\kappa(\sigma-2a)+2\kappa(b-c)-4\kappa^2=\kappa(4b-\sigma)-4\kappa^2$. With $g=c-b$ it gives the same with $c$ in place of $b$. By Lemma~\ref{lem:partner} and the symmetry in the last two labels, $[b;a,c]$ and $[c;a,b]$ have silent solutions with the same $\kappa$ and $E$. So each label can take the first place, and \eqref{bounds} holds for every $j$. Finally, for the smallest label $\sigma-2j\ge\max(a,b,c)$.
\end{proof}
At small $\kappa$ these bounds say little more than $E>\frac14$, in agreement with $E_n=C_n+L^2\to\frac14+\nu_*^2$ in Theorem~\ref{thm:main}.

\section{The converse}\label{sec:conv}
Put $H=\e^{-2\pi L}$, $B=\e^{-2\pi S}$, $A=\e^{-2\pi\eta}$. Then $X_h=HB$, $X_f=H/A$, $X_d=B/A$, and with
\begin{equation}\label{Tdef}
 T=\frac{A-H-B}{HB}-A\qquad\text{one has}\qquad T-2=\frac{\Delta}{\sqrt{X_hX_fX_d}} .
\end{equation}
If $\Delta>0$ then $T>2$, and $2\cosh(2\pi\nu_*)=T$ defines $\nu_*>0$. This is the $\nu_*$ of Theorem~\ref{thm:main}, since $T-2=4\sinh^2(\pi\nu_*)$.

\begin{theorem}\label{thm:conv}
Let $\Delta>0$. There are $\kappa_n\downarrow0$ and $\nu_n\to\nu_*$ such that \eqref{rad} with $\kappa=\kappa_n$ and $C=\frac14+\nu_n^2-L^2$ has a silent solution, and $\kappa_{n+1}/\kappa_n\to\e^{-\pi/\nu_*}$.
\end{theorem}

The proof compares \eqref{rad} with two solvable equations, one near the horizons and one far away, and controls the error for both components of the solution. Fix $0<\nu_-<\nu_*<\nu_+$ and let $\nu\in[\nu_-,\nu_+]$, $C=\frac14+\nu^2-L^2$, $0<\kappa\le\frac14$. Constants in $O(\cdot)$ are uniform in $\nu$.

\paragraph{Step 1. One system, two models.} Put $U=\sqrt D\,R$, $u=1/z$, $v=\kappa z$, and for $s=z$ or $s=v$ let $Y=(U/\sqrt s,\ \partial_{\ln s}(U/\sqrt s))^{\mathsf T}$. The two choices of $s$ differ by a constant factor. Equation \eqref{rad} becomes $\partial_{\ln z}Y=\mathcal A(u,v)Y$ with
\begin{equation}\label{system}
 \mathcal A=\begin{pmatrix}0&1\\-q&0\end{pmatrix},\qquad
 q(u,v)=v^2-\frac14+\frac{2\eta v+C}{1-u^2}+\frac{(L+Su)^2+u^2}{(1-u^2)^2}.
\end{equation}
The inner model is $\mathcal A(u,0)$ and the outer model is $\mathcal A(0,v)$, for which $q=v^2+2\eta v+\nu^2$. Both tend to $\mathcal A_0=\mathcal A(0,0)$ with $q=\nu^2$, whose flow is an oscillation and is bounded in both directions, uniformly in $\nu$.

\paragraph{Step 2. Data at the two ends.} Let $Y_i$ belong to the solution with stripped function $F(0)=1$ at the horizon. The power series of $F$ at $x=0$ has recurrence denominators $2(n+1)(n+1-\ii h)$, of modulus at least $2(n+1)^2$, and radius of convergence at least $2$. The recurrence coefficients before division grow at most quadratically in the index. More precisely, on bounded parameter sets the previous coefficient has multiplier of modulus at most $1/2+O(1/n)$ and the one before it has multiplier $O(1/n)$. Thus the coefficients are bounded by $K(3/4)^n$ locally uniformly, also for complex $\kappa$ near zero. Each coefficient is polynomial in $\kappa$, so both the series and its first spatial derivative at $x=1$ are analytic there. Undoing the prefactors, $Y_i$ at $z=2$ differs from its value for the inner model by $O(\kappa)$.

Use $s=z$ for $Y_i$ and $s=v$ for $Y_o$. Let $Y_o$ belong to the incident solution, normalized to the leading term of the Whittaker function $W_{-\ii\eta,\ii\nu}(2\ii v)$, $\arg(2\ii v)=\pi/2$. In the variable $v$ the potential of $U$ is
\[
 1+\frac{2\eta v+C}{v^2-\kappa^2}+\frac{(Lv+\kappa S)^2+\kappa^2}{(v^2-\kappa^2)^2},
\]
and for $v\ge1$ it differs from its value at $\kappa=0$ by $O(\kappa v^{-3})$. Let $F$ contain the model column and its conjugate in $(U,U_v)$ coordinates. The large-$v$ expansion \cite[\S13.19]{DLMF} gives $\det F=2\ii\e^{\pi\eta}$. For the real model potential $V_0=1+2\eta/v+E/v^2$ one has $V_0>1/2$ beyond a common radius. The derivative of $|U_v|^2+V_0|U|^2$ is $V_0'|U|^2$, with $|V_0'|=O(v^{-2})$. Integration back from infinity and compact-interval propagation bound $F,F^{-1}$ uniformly on $v\ge1$. In this basis the perturbation $B$ satisfies $\int_1^\infty\norm B\dd v\le K\kappa$. Successive terms of the Volterra iteration from the incident vector $(1,0)^{\mathsf T}$ are bounded by $(K\kappa)^n/n!$. This gives continuous dependence and an $O(\kappa)$ error at $v=1$.

\paragraph{Step 3. Propagation to the middle.} Match at $z_m=\kappa^{-1/2}$, that is $v_m=\kappa^{1/2}$. On $2\le z\le z_m$ the matrix $\mathcal A(u,v)$ differs from the inner model by $O(\kappa z)$, and $\int_2^{z_m}\kappa z\dd\ln z\le\sqrt\kappa$. On $v_m\le v\le1$ it differs from the outer model by $O(\kappa/v)$, and $\int_{v_m}^1\kappa v^{-1}\dd\ln v\le\sqrt\kappa$. The model flows are bounded, because the models differ from $\mathcal A_0$ by $O(u)$ and $O(v)$, which are integrable in $\ln z$ on their half-lines. Indeed if $M$ bounds the free flow and $K$ bounds either integrated model perturbation, all model transitions have norm at most $P=M\e^{MK}$ by Gronwall. If $\delta=O(\sqrt\kappa)$ bounds either integrated difference from the model, variation of constants bounds the exact state by $PD_0\e^{P\delta}$ for starting norm $\le D_0$. The error is at most $P\,O(\kappa)+P^2D_0\delta\e^{P\delta}$. Replacing the model columns by leading powers costs $O(\sqrt\kappa)$ in both components, by the convergent local series in $u$ and $v$ respectively. Their exponent differences $\pm2\ii\nu$ stay away from integer resonances. With $p_\pm(s)=s^{\pm\ii\nu}(1,\pm\ii\nu)^{\mathsf T}$,
\begin{equation}\label{vectors}
 Y_i(z_m)=\sum_\pm I_\pm p_\pm(z_m)+O(\sqrt\kappa),\qquad
 Y_o(v_m)=\sum_\pm O_\pm p_\pm(v_m)+O(\sqrt\kappa).
\end{equation}

\paragraph{Step 4. The coefficients.} At $\kappa=0$ the inner solution is
\[
 (z-1)^{-\ii h/2}(z+1)^{-\ii(S-L)/2}\,{}_2F_1\bigl(\half-\ii S-\ii\nu,\ \half-\ii S+\ii\nu;\ 1-\ii h;\ \tfrac{1-z}2\bigr).
\]
The connection formula for ${}_2F_1$ at large argument and the expansion of $W_{-\ii\eta,\ii\nu}$ at small argument \cite[\S15.8, \S13.14]{DLMF} give
\begin{equation}\label{coeffs}
 I_+=\frac{2^{1/2-\ii S-\ii\nu}\,\Gamma(1-\ii h)\Gamma(2\ii\nu)}{\Gamma(\half-\ii S+\ii\nu)\Gamma(\half-\ii L+\ii\nu)},\qquad
 O_+=\frac{(2\ii)^{1/2+\ii\nu}\,\Gamma(-2\ii\nu)}{\Gamma(\half+\ii\eta-\ii\nu)} ,
\end{equation}
and $I_-,O_-$ follow by $\nu\to-\nu$. The powers use principal logarithms. In particular $|(2\ii)^{2\ii\nu}|=\e^{-\pi\nu}$. The coefficients are continuous and bounded away from zero on the fixed interval. Let $\rho(\nu)=I_+O_-/(I_-O_+)$ and $t=\e^{2\pi\nu}$. From $|\Gamma(\half+\ii x)|^2=\pi/\cosh\pi x$ \cite[\S5.4]{DLMF},
\begin{equation}\label{modulus}
 |\rho|^2=\frac{(1+Ht)(1+Bt)\,t\,(t+A)}{(t+H)(t+B)(1+At)},\qquad
 |\rho|^2-1=\frac{(t^2-1)\,HB\,t\,\bigl(t+t^{-1}-T\bigr)}{(t+H)(t+B)(1+At)} .
\end{equation}
So $|\rho(\nu)|=1$ holds for $\nu>0$ exactly at $\nu=\nu_*$, and $|\rho|$ has nonzero derivative there.

\paragraph{Step 5. Exact zeros.} A silent solution exists if and only if $Y_i(z_m)$ and $Y_o(v_m)$ are parallel. By \eqref{vectors} and $z_m/v_m=1/\kappa$, their determinant divided by $-2\ii\nu I_-O_+\kappa^{-\ii\nu}$ is
\begin{equation}\label{test}
 \mathcal D(\nu,\kappa)=\rho(\nu)-\kappa^{2\ii\nu}+O(\sqrt\kappa),
\end{equation}
and it is continuous. Choose a continuous $\psi=\arg\rho$ near $\nu_*$ and set $\ln\kappa=(\psi(\nu)+s-2\pi n)/(2\nu)$. On a small closed rectangle around $(\nu,s)=(\nu_*,0)$ the functions $\e^{-\ii\psi}\mathcal D$ converge uniformly, as $n\to\infty$, to $g(\nu,s)=|\rho(\nu)|-\e^{\ii s}$. This $g$ has its only zero in the rectangle at the centre, with invertible real derivative, so its winding number on the boundary is $\pm1$. The boundary minimum of $|g|$ is positive, so straight-line homotopy preserves the winding for large $n$. Hence there is an exact zero $(\nu_n,s_n)$ in the rectangle. These zeros approach the unique zero of $g$ by compactness. The local inverse bound for $g$ and \eqref{test} give $|\nu_n-\nu_*|+|s_n|=O(\sqrt{\kappa_n})$, which is exponentially small in $n$. Therefore
\begin{equation}\label{ladder}
 \ln\kappa_n=\frac{\psi(\nu_*)-2\pi n}{2\nu_*}+O(n\sqrt{\kappa_n}),
\end{equation}
which gives the ratio. \qed

The argument proves existence. It does not show that these are all silent solutions.

\section{The triangle on the sphere}\label{sec:sphere}
\begin{figure}[!ht]
\centering\includegraphics[width=\textwidth]{figures/fig1_triangle.pdf}
\caption{The worked triangle and its projection into the $(\alpha_f,\alpha_d)$ plane. For each fixed $\alpha_h$ the admissible points lie strictly above its line. Shading uses the example's $\alpha_h\simeq89.999999^\circ$, whose line is visually indistinguishable from the limiting $90^\circ$ line.}
\label{fig:tri}
\end{figure}
\begin{proof}[Proof of \textup{(iii)}$\Leftrightarrow$\textup{(iv)}]
Let $\alpha,\beta,\gamma\in(0,\pi/2)$ and $s=\half(\alpha+\beta+\gamma)$. The matrix
\[
 M=\begin{pmatrix}1&-\cos\gamma&-\cos\beta\\-\cos\gamma&1&-\cos\alpha\\-\cos\beta&-\cos\alpha&1\end{pmatrix},\qquad
 \det M=\Delta=-4\cos s\,\cos(s-\alpha)\cos(s-\beta)\cos(s-\gamma),
\]
has positive $1\times1$ and $2\times2$ leading minors. The last three cosines are positive. So $M$ is positive definite exactly if $s>\pi/2$. In that case $M$ is the Gram matrix of three unit vectors in $\mathbb R^3$, which we take as inward normals of three hemispheres. Their intersection is a spherical triangle with angles $\alpha,\beta,\gamma$, since the angle between two sides is the supplement of the angle between the normals. Conversely, the normals of a nondegenerate triangle are linearly independent, and $M$ is positive definite. The condition is classical. See Eremenko \cite{Eremenko} for arbitrary angles.
\end{proof}

The triangle also fixes the asymptotic spacing of the sequence in Theorem~\ref{thm:conv}:
\begin{equation}\label{shape}
 \sinh^2(\pi\nu_*)=\frac{-\cos s\,\cos(s-\alpha_h)\cos(s-\alpha_f)\cos(s-\alpha_d)}{\cos\alpha_h\cos\alpha_f\cos\alpha_d} .
\end{equation}
The sum of the angles alone does not determine it. The triangles $(61,61,61)^\circ$ and $(89,47,47)^\circ$ have the same sum and hence the same area, but $\kappa_n/\kappa_{n+1}$ tends to $2.78\times10^{11}$ for the first and to $1.05\times10^4$ for the second. If the sum tends to $\pi$ while the angles stay away from $\pi/2$, then $\nu_*\to0$ and the limiting ratios $\kappa_n/\kappa_{n+1}$ diverge.

We do not claim that the sphere has a dynamical meaning here. The proof of necessity produces the inequality, and the inequality is that of a spherical triangle.

\section{Consequences for black holes}\label{sec:bh}
\subsection{Dictionary}\label{sec:dict}
Use $G=c=\hbar=k_B=1$ and black-hole mass $M=1$. Let $j$ be the spin parameter, $Q$ the charge, and $\varepsilon=\sqrt{1-j^2-Q^2}>0$, so that the horizons are at $r_\pm=1\pm\varepsilon$ and $r=1+\varepsilon z$. Consider a scalar field of mass $\mu\ge0$ and charge $q$, frequency $\omega>\mu$, momentum $p=\sqrt{\omega^2-\mu^2}$, and angular indices $\ell,m$. In the convention of \cite[\S II]{BC}, removing the factor $\sqrt{r^2+j^2}$ from their radial function gives
\[
 \frac{\mathrm d}{\mathrm dr}\Bigl(\varepsilon^2D\,\frac{\mathrm dR}{\mathrm dr}\Bigr)+\Bigl[\frac{K^2}{\varepsilon^2D}-\mu^2r^2-\lambda\Bigr]R=0,\qquad K=(r^2+j^2)\omega-jm-qQr,
\]
with $\lambda=\Lambda_{\ell m}+j^2\omega^2-2jm\omega$, where $\Lambda_{\ell m}$ is the eigenvalue of $-\nabla^2_{S^2}-j^2p^2\cos^2\theta$ in the sector $m$ that tends to $\ell(\ell+1)$. It takes the form \eqref{rad} with $\kappa=\varepsilon p$ and
\begin{equation}\label{dict}
 L=2\omega-qQ,\quad S=\frac{L-Q^2\omega-jm}{\varepsilon},\quad \eta=\frac{\omega L-\mu^2}{p},\quad
 C=2\varepsilon\omega S-(1+\varepsilon^2)\mu^2-\lambda .
\end{equation}
Put $A_+=r_+^2+j^2$, $\Omega_H=j/A_+$, $\Phi_H=Qr_+/A_+$ and $T_H=\varepsilon/(2\pi A_+)$. Since $\varepsilon h=K(r_+)$, $2\pi h=(\omega-m\Omega_H-q\Phi_H)/T_H$. For $j=Q=0$ the point $z=-1$ is $r=0$ and not an inner horizon. Then $L=S$, equation \eqref{rad} keeps its form, and the proofs, which use only $z\ge1$ and its continuation into the fourth quadrant of $z-1$, apply unchanged.

\subsection{No silence without mass and repulsion}
\begin{corollary}\label{cor:neutral}
If a scalar wave on a subextremal Kerr--Newman black hole has zero reflection at a real frequency $\omega>\mu$, then $\mu>0$ and
\[
 qQ>\omega-\sqrt{\omega^2-\mu^2}>0 .
\]
In particular no massless and no electrically neutral scalar wave is silent, and no scalar wave is silent on a Schwarzschild or Kerr black hole.
\end{corollary}
\begin{proof}
From \eqref{dict}, $f=L-\eta=(\omega-p)(qQ-\omega+p)/p$. Theorem~\ref{thm:main} requires $f>0$. If $\mu=0$, then $\omega=p$ and $f=0$. Otherwise $\omega-p>0$, so the second factor must be positive.
\end{proof}

\subsection{The price of silence}
\begin{corollary}\label{cor:price}
Every silent scalar wave on a subextremal Kerr--Newman black hole satisfies
\begin{equation}\label{price}
 \frac{\omega-m\Omega_H-q\Phi_H}{T_H}>2\ln\bigl(1+2\e^{2\pi\eta}\bigr).
\end{equation}
For the radial equation \eqref{rad} at any fixed real $\eta$, with $L,S,\kappa,C$ free, the right side is the infimum of $2\pi h$ over all silent solutions. It is not attained.
\end{corollary}
\begin{proof}
Let $x=\e^{-\pi h}$. Then $\sqrt{X_fX_d}=x\,\e^{2\pi\eta}$, and $X_f+X_d\ge2\sqrt{X_fX_d}$. Insert this in $\Delta>0$ to get $1-x^2>2x(1+x)\e^{2\pi\eta}$, hence $1/x>1+2\e^{2\pi\eta}$. For $L=S$ there is equality in the intermediate step, so every larger $h$ gives $\Delta>0$, and Theorem~\ref{thm:main} supplies a silent solution.
\end{proof}
The left side of \eqref{price} is a detuning measured in units of temperature. The bound does not mean that a silent wave deposits a fixed amount of energy.

\subsection{Only finitely many modes}
\begin{corollary}\label{cor:finite}
Fix a subextremal Kerr--Newman hole, a scalar field and a real frequency $\omega>\mu$. Every mode $(\ell,m)$ with zero reflection satisfies
\[
 \Lambda_{\ell m}<L^2+2\omega L-(2Q^2+j^2)\omega^2-(1+\varepsilon^2)\mu^2-\tfrac14 ,
\]
and $\Lambda_{\ell m}\ge\ell(\ell+1)-j^2p^2$. So at most finitely many modes can be silent at that frequency.
\end{corollary}
\begin{proof}
In \eqref{dict} the terms $2jm\omega$ from $S$ and from $\lambda$ cancel in $C$. So $E=C+L^2$ equals the right side plus $\frac14-\Lambda_{\ell m}$, and $E>\frac14$ by Proposition~\ref{prop:energy}. The lower bound on $\Lambda_{\ell m}$ is the min-max principle with $-j^2p^2\cos^2\theta\ge-j^2p^2$.
\end{proof}

\begin{remark}\label{rem:count}
Zero reflection is one complex equation, that is, two real ones. For a fixed hole, field and angular mode only $\omega$ can be varied, so one does not expect silence in general, and the converse does not supply it. Which black holes and fields do carry silent waves is a separate question. We work out one example in detail in the next section.
\end{remark}

\section{A worked example and numerical checks}\label{sec:num}
\paragraph{Example.} Take a nonrotating hole with $Q^2=0.99$ and a wave with $\mu=1$, $\ell=m=0$. There is a silent wave with
\begin{equation}\label{example}
 \frac p\omega=0.922527684226081\ldots,\qquad qQ=2.341230736415760\ldots
\end{equation}
Table~\ref{tab:ex} lists its exponents and angles. Two implementations, one using the stripped equation and one its normal form, agree. A computation with interval arithmetic, described in Appendix~\ref{app:cert}, shows that a square of half-width $10^{-65}$ in $(p/\omega,qQ)$, around a centre whose first digits are \eqref{example}, contains exactly one zero, and that this zero is simple. Figure~\ref{fig:echo} shows the reflected fraction at other momenta, for the same hole and the same field.

\begin{table}[!ht]
\centering\small
\begin{tabular}{lrrr@{\qquad}l}
\toprule
& $h$ & $f$ & $d$ & \\\midrule
exponent & 5.5992235 & 0.1797547 & 0.0968904 & $\Delta=0.1327691$\\
angle & $90.000^\circ$ & $55.353^\circ$ & $42.475^\circ$ & sum $187.828^\circ$\\\bottomrule
\end{tabular}
\caption{Rounded values. The largest angle is acute, $\alpha_h\simeq89.999999^\circ$. The left side of \eqref{price} is $35.181$ and the right side is $34.829$.}
\label{tab:ex}
\end{table}

\begin{figure}[!ht]
\centering\includegraphics[width=.92\textwidth]{figures/fig2_echo.pdf}
\caption{Reflected flux fraction for the fixed field and hole of \eqref{example} at $\ell=0$. Triangles mark samples that pass the test. The exact zero is marked by its momentum only, since zero has no logarithm. The largest sampled fraction is $1.09604$ at $p/\mu=1.82$. Values above one indicate superradiance.}
\label{fig:echo}
\end{figure}

\paragraph{One triangle, different reflections.} Keep the hole, field and frequency at the certified pair and set $m=0$. Changing $\ell$ preserves $h,f,d$ and $\kappa$ but changes $C$ by $-\ell(\ell+1)$. The same triangle thus accompanies the following reflected flux fractions, rounded from enclosures on the entire square for $\ell\ge1$. The zero is at the certified pair.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
$\ell$&0&1&2&3&4&5\\\midrule
Fraction & $0$ & $1.632\times10^{-11}$ & $5.848\times10^{-8}$ & $2.834\times10^{-4}$ & $0.664955$ & $0.999948$\\\bottomrule
\end{tabular}
\end{center}
The modes differ in $E$, so Proposition~\ref{prop:energy} can tell them apart. Write $E_\ell=E_0-\ell(\ell+1)$. Since $4h-\sigma=2(h+\eta)$, the second bound with $j=h$ is the strongest here. On the whole certified square, interval evaluation gives
\[
 4.5202754344<E_0-\tfrac14-2\kappa(h+\eta)+4\kappa^2<4.5202754345 .
\]
So $\ell(\ell+1)<4.5202754345$ is necessary, and no mode with $\ell\ge2$ can be silent there. The mode $\ell=1$ passes the triangle test and all bounds of Proposition~\ref{prop:energy}, yet its reflected fraction is strictly positive. Together these conditions are still not sufficient.

\paragraph{Checks.} The following numerical experiments are separate from the interval argument.
\begin{enumerate}
\item Symbolic checks include \eqref{sym}, \eqref{strip}, \eqref{kernelid}, the modulus factorization in \eqref{modulus} and \eqref{dict}. Quadrature on two rays for two candidate solutions reproduces $|N_{ab}|^2$ in \eqref{Nab} to relative error below $2\times10^{-16}$ and the normalized partner value at $y=3$ to below $4\times10^{-17}$. Two separate integrations along the ray at the decimal centre of the worked example reproduce \eqref{energy} to relative error below $10^{-20}$. The one that keeps the boundary terms of a finite interval also uses the other two labels in first place.
\item For each of three triples we computed candidates at six successive phase indices (Figure~\ref{fig:ladder}). The last ratio in each sample agrees with $\e^{-\pi/\nu_*}$ to within one part in $10^6$. This does not count intervening zeros.
\item For ten seeded choices of charged holes, field masses and angular modes, we varied $\ln p$ and $\beta=(\omega-qQ)/p$, hence also the field charge. We seeded Newton iteration at interior local minima along the $\beta$ rows of a $41\times53$ grid, without screening by $\Delta$. We retained 36 distinct numerical candidates on eight holes using the residual and separation tests in \texttt{search\_holes.py}. A separate integration at the stored $(\ln p,\beta)$, without refitting, gives amplitude ratios below $8\times10^{-34}$. All 36 satisfy \eqref{bounds} and have $\Delta>0$, from $7.39\times10^{-21}$ to $1.34\times10^{-3}$. Nineteen angle sums round to $180.000000^\circ$. The smallest computed excess is about $1.81\times10^{-9}$ degrees. These searches are neither exhaustive nor interval certificates.
\end{enumerate}

\begin{figure}[!ht]
\centering\includegraphics[width=\textwidth]{figures/fig3_ladder.pdf}
\caption{Six phase indices per triple. Markers give computed $\ln\kappa_n$ and lines give the leading prediction in \eqref{ladder}. The right panel shows absolute log-position errors with $\sqrt\kappa$ as a scale reference, not an error envelope.}
\label{fig:ladder}
\end{figure}

\paragraph{Code and data.} The verification archive includes scripts, tables, logs, figure generation, checksums and detailed interval estimates. The analytic theorem is independent of the computations. The physical example uses them.

\section{Relation to earlier work}\label{sec:prior}
Our literature search did not locate the condition of Theorem~\ref{thm:main}, but an equivalent statement may exist elsewhere. We make no claim of priority.

\emph{Transforms.} Whiting's mode stability transform \cite{Whiting} and real-frequency results for Kerr \cite{SR,AMPW} and Kerr--Newman \cite{Civin} address a different boundary problem, with an outgoing condition at infinity. Our wave is incident there. See also the parameter exchanges in \cite[Prop.~2.8 and Cor.~2.9]{CTdC} and the Fourier pairing in \cite{PV}. The sharp operator norm in Lemma~\ref{lem:norm} is due to Merzon and Sadov \cite[Theorem~1(b)]{MS}.

\emph{Connection formulas.} Monodromy approaches to scattering include \cite[\S4]{CLMR} and \cite[(3.13)]{CN}. In the latter, the vanishing condition in (5.5) concerns angular regularity. Bonelli et al.\ \cite[\S5.1]{BIPT} use confluent Heun connections in Kerr scattering. In the charged nonrotating case \cite[(2.16), (2.21)--(2.23), (B.6)]{BPT} gives the relevant amplitudes explicitly. Their solution ingoing at the horizon behaves at infinity like $C_{++}\e^{L_{\rm B}z_{\rm B}/2}z_{\rm B}^{-m_3}+C_{+-}\e^{-L_{\rm B}z_{\rm B}/2}z_{\rm B}^{m_3}$. With $z_{\rm B}=(z+1)/2$, $L_{\rm B}=-4\ii\kappa$ and $m_3=\ii\eta$ the first term is incident, so silence is $C_{+-}=0$ with $C_{++}\ne0$. Our question is which triples admit such cancellation with real radial controls.

\emph{Zeros and oscillations.} Plestid, Burgess and O'Dell \cite[(5.17)--(5.21)]{PBO} discuss total absorption in an inverse-square model. For tuned absorbing data their equations imply a geometric sequence of positive energies. Bredberg et al.\ \cite[(4.31)--(4.32)]{BHSS} obtain log-periodic oscillations in near-extremal Kerr absorption. Oscillation alone does not imply vanishing reflection. See also gravitational total-transmission modes of Kerr at complex frequency \cite{TTM} and absorption of charged massive scalars \cite{BC}.

\section{Open questions}
Which admissible triples are physically realized when the angular spectrum and black-hole constraints are imposed? Is there a comparable test for other spins? A literal unitary interpretation of the sphere for the full radial monodromy would fail. The outer horizon has multipliers $\e^{\pm\pi h}$, off the unit circle for $h>0$.

\appendix
\section{Local certificate for the worked example}\label{app:cert}
Set $p/\omega=v_0+x$, $qQ=b_0+y$ at the exact decimal centres in \texttt{certificate/rn\_interval.py}. With $t=p(r-r_+)$, $P=t(t+2\kappa)$ and $U=\sqrt P\,R$, one has
\[
 U''+\mathcal VU=0,\qquad
 \mathcal V=1+\frac{2\eta(t+\kappa)+C}{P}+\frac{(Lt+\kappa h)^2+\kappa^2}{P^2}.
\]
The companion \texttt{certificate/CALCULATION.md} gives the recurrences and majorants used by \texttt{certificate/verify.py}. We summarize how the bounds establish existence.

\paragraph{Finite and incident data.} At $t_0=1/20$ use $(t/t_0)^{(1-\ii h)/2}$ times the normalized Frobenius series through degree 580. Its coefficient bound $10^5\,2^{-n}$ gives tails below $10^{-160}$ for value and derivative. At real sample points propagate to $T=220$ with $0.005\le d\le\min(t/5,2)$ and degree 361. On $|s-t|\le4d$, $d^2|\mathcal V(s)|<100$ for $\ell\le5$. Cauchy's bound on the transfer tails is $\e^{40}\sum_{n>361}(1+200n)4^{-n}<10^{-175}$.

Write the incident solution as $\e^{-\ii t}t^{-\ii\eta}J$ and $G=J'-\ii(1+\eta/T)J$ at $T$. For the trial series through degree 400 in $T/t$, the residual on $t=T-\ii s$, $s\ge0$, is bounded by $2\times10^{-128}/|t|^2$ in the stripped equation. The twice-integrated error operator has norm at most $80\pi/(3.8T)<0.31$. The errors in $J$ and $J'$ are below $10^{-128}$. With $F=UG-U'J$ the reflected fraction at real parameters is $|F|^2/|U\bar G-U'\bar J|^2$ by the Wronskians.

\paragraph{A zero for $\ell=0$.} On the complex polydisc of radius $D_0=10^{-4}$ the incident construction is uniformly convergent and holomorphic. There $|F|\le M_0=10^{37}$ and $|F-F_N|<\epsilon=10^{-91}$, where $F_N$ truncates only the incident column. The program encloses $|F_N(0)|<10^{-98}$ and $\norm{B^{-1}}_\infty<10^6$ for the real two-component forward difference matrix of $F_N$ at step $s=10^{-64}$. For $r=10^{-65}$, Cauchy's coefficient bound $M_0/D_0^j$ at total degree $j$ gives on the real square of radius $r$
\[
 \norm{DF-B}_\infty\le\frac{M_0}{D_0}\left(\frac{2}{(1-r/D_0)^3}-2\right)
 +\frac{2M_0s}{D_0^2(1-s/D_0)}+\frac{4\epsilon}{s}.
\]
These terms bound derivative variation, two chord errors and endpoint truncation. Thus $X\mapsto X-B^{-1}F(X)$ has Lipschitz constant below $10^{-12}$ and centre displacement below $2\times10^{-85}$. It contracts the square into itself, giving a unique zero there. Since $\norm{I-B^{-1}DF}_\infty<1$, $DF$ is invertible at that zero, which is therefore simple. For $\ell=1,\ldots,5$ direct ball evaluation on that whole real square bounds the reflected fractions away from zero. This is a computer-assisted argument, without proof-assistant formalization.


\begin{thebibliography}{99}\small\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\bibitem{AMPW} L.~Andersson, S.~Ma, C.~Paganini, B.~F.~Whiting, \emph{Mode stability on the real axis}, J.~Math. Phys. \textbf{58} (2017) 072501, \href{https://doi.org/10.1063/1.4991656}{doi:10.1063/1.4991656}, \arx{1607.02759}.
\bibitem{BC} C.~L.~Benone, L.~C.~B.~Crispino, \emph{Massive and charged scalar field in Kerr--Newman spacetime: absorption and superradiance}, Phys. Rev.~D \textbf{99} (2019) 044009, \arx{1901.05592}.
\bibitem{BIPT} G.~Bonelli, C.~Iossa, D.~Panea Lichtig, A.~Tanzini, \emph{Exact solution of Kerr black hole perturbations via CFT$_2$ and instanton counting. Greybody factor, quasinormal modes and Love numbers}, Phys. Rev.~D \textbf{105} (2022) 044047, \arx{2105.04483}.
\bibitem{BPT} G.~Bonelli, G.~Prieto-Varela, A.~Tanzini, \emph{Revisiting the greybody factor of near-extremal black holes: Heun analysis and Schwarzian corrections}, \href{https://arxiv.org/html/2612.36954v1}{arXiv:2612.36954v1} (2026).
\bibitem{BHSS} I.~Bredberg, T.~Hartman, W.~Song, A.~Strominger, \emph{Black hole superradiance from Kerr/CFT}, JHEP \textbf{04} (2010) 019, \arx{0907.3477}.
\bibitem{CN} B.~Carneiro da Cunha, F.~Novaes, \emph{Kerr scattering coefficients via isomonodromy}, JHEP \textbf{11} (2015) 144, \arx{1506.06588}.
\bibitem{Civin} D.~Civin, \emph{Quantitative mode stability for the wave equation on the Kerr--Newman spacetime}, \arx{1405.3620} (2014).
\bibitem{CTdC} M.~Casals, R.~Teixeira da Costa, \emph{Hidden spectral symmetries and mode stability of subextremal Kerr(-de Sitter) black holes}, Commun. Math. Phys. \textbf{394} (2022) 797--832, \arx{2105.13329}.
\bibitem{CLMR} A.~Castro, J.~M.~Lapan, A.~Maloney, M.~J.~Rodriguez, \emph{Black hole scattering from monodromy}, Class. Quantum Grav. \textbf{30} (2013) 165005, \arx{1304.3781}.
\bibitem{TTM} C.~Chen, X.~Zhang, Z.~Cao, J.~Jing, S.~Long, \emph{Complete total-transmission modes of Kerr black holes}, \arx{2609.39609} (2026).
\bibitem{DLMF} \emph{NIST Digital Library of Mathematical Functions}, \href{https://dlmf.nist.gov/5.4}{\S5.4}, \href{https://dlmf.nist.gov/13.14}{\S13.14}, \href{https://dlmf.nist.gov/13.19}{\S13.19}, \href{https://dlmf.nist.gov/15.8}{\S15.8}.
\bibitem{Eremenko} A.~Eremenko, \emph{Metrics of positive curvature with conic singularities on the sphere}, Proc. Amer. Math. Soc. \textbf{132} (2004) 3349--3355, \href{https://arxiv.org/abs/math/0208025}{arXiv:math/0208025}.
\bibitem{MS} A.~Merzon, S.~Sadov, \emph{Hausdorff--Young type theorems for the Laplace transform restricted to a ray or to a curve in the complex plane}, \arx{1109.6085} (2011).
\bibitem{PV} O.~Petersen, A.~Vasy, \emph{Dual modes in Kerr spacetimes and the Whiting transform: mode stability revisited}, \arx{2608.26034} (2026).
\bibitem{PBO} R.~Plestid, C.~P.~Burgess, D.~H.~J.~O'Dell, \emph{Fall to the centre in atom traps and point-particle EFT for absorptive systems}, JHEP \textbf{08} (2018) 059, \arx{1804.10324}.
\bibitem{SR} Y.~Shlapentokh-Rothman, \emph{Quantitative mode stability for the wave equation on the Kerr spacetime}, Ann. Henri Poincar\'e \textbf{16} (2015) 289--345, \arx{1302.6902}.
\bibitem{Whiting} B.~F.~Whiting, \emph{Mode stability of the Kerr black hole}, J.~Math. Phys. \textbf{30} (1989) 1301--1305, \href{https://doi.org/10.1063/1.528308}{doi:10.1063/1.528308}.
\end{thebibliography}
\end{document}